\documentclass[11pt]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,bm,booktabs,microtype,graphicx}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\usepackage{float,longtable}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}
\theoremstyle{remark}
\newtheorem{remark}{Remark}
\theoremstyle{plain}
\newcommand{\E}{\mathbb E}
\newcommand{\atanh}{\operatorname{atanh}}
\newcommand{\dd}{\mathrm d}
\numberwithin{equation}{section}
\title{Three mean readouts identify charge dynamics\\in a capacitively coupled circuit}
\author{Rongzhen Dai\\Independent Researcher, Yangzhou, Jiangsu 225000, China\\
Corresponding author: \texttt{dairongzhen3@gmail.com}\\ORCID: 0009-0005-7165-0080}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Which stationary charge measurements determine kinetic rates and a contact's contribution to pair mutual information?
For three capacitively coupled single-electron sites $S,M,E$ with calibrated coupling energies and reservoir temperatures, we prove that total jump activity $K$, contact $M$'s activity $K_M$ and its mean heat current $J_M$ uniquely determine the three state-independent Fermi attempt rates throughout the positive-rate domain.
Activities count jumps in both directions.
The three contact activities provide a second globally sufficient readout; monotonicity along complete level sets excludes distinct inverse branches.
Two settings have identical heat currents, total activity and single-site mean occupations, but the $M$-contact contribution to the rate of change of the $S,M$ occupations' mutual information $I(S:M)$ has opposite signs.
Contact-resolved activity removes this ambiguity.
For the sign alone, we derive an exact zero-contribution boundary and a sharp threshold: $K_M/K\ge0.7155855\ldots$ guarantees a positive contribution in the nominal model.
A uniform sufficient threshold of $0.82$ remains valid when each of the three coupling energies and three reservoir temperatures varies by $\pm0.1\%$, with one-site energies kept compensated.
Verified inverse enclosures and explicit missed-event and label-error bounds translate supplied simultaneous mean intervals into rate and sign guarantees.
These results specify the stationary summaries sufficient for full kinetic reconstruction and for a sign decision in the same nonequilibrium circuit.
\end{abstract}

\section{Introduction}
An electrostatic interaction makes the energy of an electron entering one site depend on the charges at its neighbors.
The resulting charge motion can continually build and erase correlations even in a stationary circuit.
For such electrostatically coupled charges, the measurement question is concrete: which retained electrical measurements determine that exchange?
Mean energy transport is one natural record; the frequency of charge jumps supplies a complementary kinetic record.

Theoretical models and on-chip realizations of capacitively coupled single-electron devices establish their information-powered operation \cite{Strasberg2013,Koski2015}, with a framework for resolving continuous information contributions \cite{Horowitz2014}.
Related thermodynamic models show how reservoir couplings control heat-current magnitudes and directions \cite{Man2016}, while triple-dot models connect nonthermal resources, information and current fluctuations \cite{Monsel2026}.
Activity provides a complementary description of that motion: finite-time subsystem activity budgets constrain information-processing costs \cite{Kamijima2025}, and nonreciprocal dot--reservoir couplings control information flow in double-dot engines \cite{Feng2026}.
These connections motivate asking which steady electrical summaries retain enough information to identify the kinetics.

The answer depends on the dynamical data supplied to the inverse problem.
A complete stroboscopic propagator determines the generator under operational uniqueness conditions \cite{Bauer2025}; Frezzato's mean-time formulation uses directed-transition recurrence means and reference-transition occurrence means \cite{Frezzato2020,FrezzatoErratum2020}.
For partially observed networks, visible-event frequencies and waiting times reveal dissipation and network structure \cite{Harunari2022}; short-time waiting-time limits, together with visible-event frequencies, recover visible rates and boundary-state probabilities \cite{Maier2024}, and a suitable directed observation geometry permits reconstruction from complete cross-waiting-time laws \cite{Gu2026}.
Inverse counting statistics uses long-time counting cumulants to recover characteristic-polynomial or spectral information and compatible kinetic descriptions \cite{Bruderer2014,Stegmann2017}.
Maximum Caliber instead selects a kinetic model from stationary populations and dynamical constraints by a path-entropy principle \cite{Dixit2014}.
Together, these approaches make the retained statistics and the specified model family central to any claim of reconstruction.

Here we fix an electrostatic energy and reservoir temperatures and retain three scalar means:
the total jump activity $K$, the activity $K_M$ of contact $M$, and its heat current $J_M$.
We prove that these means identify every positive constant attempt rate in the specified three-contact Fermi family.
Three measurements for three unknowns can still leave distinct inverse branches.
We exclude those branches by proving monotonicity along complete level sets, including their boundaries.
We then establish a second complete readout: the three contact activities $(K_S,K_M,K_E)$.
This count-only alternative uses the distribution of jumps across contacts to recover the same dynamics.
A relative conditioning comparison quantifies how the choice of readouts affects the local inverse.

The same model makes the role of $K_M$ visible.
Two settings have identical mean heat currents at every contact, identical $K$, and identical single-site mean occupations, while the selected contact increases pair mutual information in one setting and decreases it in the other.
Adding $K_M$ closes this ambiguity throughout the rate domain.
Finite resolution and finite statistics already affect thermodynamic estimators \cite{Fritz2025,Gingrich2026}.
We propagate supplied bounds on the three means through our global inverse to obtain reliable signs.
We also solve the direction task directly: a zero-contribution curve separates signs, and a high selected-contact activity fraction fixes a positive contribution using two activity means.
A uniform calibration allowance and explicit count-bias bounds connect that decision to a sampled charge-state trajectory.

\section{Electrostatically coupled charges and measured means}
\label{sec:model}
Let $n_r\in\{0,1\}$ denote the occupation of site $r\in\{S,M,E\}$ and put $\sigma_r=2n_r-1$.
Energies and temperatures use a fixed energy unit, with $k_B=1$.
The calibrated charging energy and temperatures are
\begin{equation}
 H(\bm\sigma)=\frac{2\sigma_S\sigma_M+\sigma_S\sigma_E+
 3\sigma_M\sigma_E}{4},\qquad
 (T_S,T_M,T_E)=\left(\frac65,1,\frac72\right).
 \label{eq:H}
\end{equation}
All reservoir chemical potentials are equal and set to zero; static gate offsets cancel the one-site energy terms.
The occupation of site $E$ is dynamical and feeds back on the other two sites.
Figure~\ref{fig:model} summarizes the couplings, contacts and readouts.

\begin{figure}[ht]
 \centering
 \includegraphics[width=0.95\textwidth]{Figure_1.pdf}
 \caption{Calibrated charge circuit and stationary readouts.
 Links between the binary occupation sites denote the pair capacitive couplings in \eqref{eq:H}; each site exchanges charge only with its labeled reservoir at the displayed temperature and attempt rate.
 The contact observables are jump activities $K_r$ and heat currents $J_r$ into the circuit.}
 \label{fig:model}
\end{figure}

Only one site changes in a transition.
For the state $\bm\sigma^r$ with $\sigma_r$ flipped, its rate is
\begin{equation}
 w_r(\bm\sigma)=
 \frac{\gamma_r}{1+\exp\{[H(\bm\sigma^r)-H(\bm\sigma)]/T_r\}},
 \quad (\gamma_S,\gamma_M,\gamma_E)=(s,g,e)\in(0,\infty)^3 .
 \label{eq:rates}
\end{equation}
Each contact has its specified reservoir and a state-independent attempt rate.
The rates obey local detailed balance.
The eight-state chain is irreducible, with a unique strictly positive stationary distribution $p$.
Global charge complementation leaves its dynamics invariant, giving $\E n_r=1/2$.

The mean physical jump activities and heat currents into the circuit are
\begin{align}
 K_r&=\sum_{\bm\sigma}p(\bm\sigma)w_r(\bm\sigma),\qquad K=K_S+K_M+K_E,\nonumber\\
 J_r&=\sum_{\bm\sigma}p(\bm\sigma)w_r(\bm\sigma)
 [H(\bm\sigma^r)-H(\bm\sigma)] .
 \label{eq:observations}
\end{align}
Thus $\sum_rJ_r=0$ at stationarity.
Activity counts realized jumps in both directions.
A sampled change count requires response correction when intermediate jumps are missed.

Physical time is denoted by $\tau$.
Write $c=\E(\sigma_S\sigma_M)$, $t=\E(\sigma_S\sigma_E)$ and $v=\E(\sigma_M\sigma_E)$ for the stationary pair correlations.
Complementation symmetry gives
\begin{equation}
 p(\bm\sigma)=\frac{1+c\sigma_S\sigma_M+
 t\sigma_S\sigma_E+v\sigma_M\sigma_E}{8}.
 \label{eq:p}
\end{equation}
Define
\begin{align}
 a(j,k,T)&=\frac{\tanh[(j+k)/(4T)]+\tanh[(j-k)/(4T)]}{2},\nonumber\\
 b(j,k,T)&=\frac{\tanh[(j+k)/(4T)]-\tanh[(j-k)/(4T)]}{2},
 \label{eq:ab}
\end{align}
with
\begin{align*}
 A&=a(2,1,6/5),& B&=b(2,1,6/5),\\
 C&=a(2,3,1),& D&=b(2,3,1),\\
 F&=a(1,3,7/2),& G&=b(1,3,7/2).
\end{align*}
The stationary moment equations are
\begin{equation}
 \begin{pmatrix}s+g&gD&sB\\eG&s+e&sA\\eF&gC&g+e\end{pmatrix}
 \begin{pmatrix}c\\t\\v\end{pmatrix}
 =
 \begin{pmatrix}-sA-gC\\-sB-eF\\-gD-eG\end{pmatrix}.
 \label{eq:moment-matrix}
\end{equation}
Let
\begin{equation}
 j=-g(c+C+Dt),\quad k=-e(t+F+Gc),\quad l=-e(v+G+Fc).
 \label{eq:drifts}
\end{equation}
Here $j$ is contact $M$'s contribution to $\dd c/\dd\tau$, where $\tau$ denotes physical time.
Stationarity yields
\begin{align}
 (J_S,J_M,J_E)&=\frac14(-2j-k,\,2j-3l,\,k+3l),\nonumber\\
 (K_S,K_M,K_E)&=\frac12
 \big(s(1+Ac+Bt),\,g(1+Cc+Dv),\,e(1+Ft+Gv)\big).
 \label{eq:heat-activity}
\end{align}
The pair mutual information and its contact contribution are
\begin{equation}
 I(S:M)=\frac{1+c}{2}\log(1+c)+\frac{1-c}{2}\log(1-c),
 \qquad \ell_M=\atanh(c)\,j .
 \label{eq:information}
\end{equation}
Natural logarithms give $\ell_M$ in nats per time unit.
This is contact $M$'s contribution to the change of $I(S:M)$ in the continuous-information-flow framework \cite{Horowitz2014}.
At stationarity the $S$ contribution is $-\ell_M$ and the total derivative vanishes.
Its sign specifies whether the selected contact increases or decreases the pair mutual information.

\section{Why three mean readouts suffice}
\label{sec:inverse}
\begin{theorem}[Global identification from three means]
\label{thm:global}
For \eqref{eq:H}--\eqref{eq:rates}, the map
$(s,g,e)\mapsto(K,K_M,J_M)$ is injective on $(0,\infty)^3$.
Its value uniquely determines the stationary distribution and $\ell_M$.
\end{theorem}
Multiplying every attempt rate by the same factor leaves $p$ unchanged and multiplies currents and activities by that factor.
Set $x=g/s>0$, $y=e/s>0$ and normalize $s=1$ temporarily.
The activity fraction and heat per jump are
\begin{equation}
 \rho(x,y)=K_M/K,\qquad h(x,y)=J_M/K .
 \label{eq:rhoh}
\end{equation}
Here $h$ uses the fixed energy unit of \eqref{eq:H}.
These ratios determine the rate shape; $K$ restores the time scale.

Let $\Delta$ be the determinant of the normalized matrix in \eqref{eq:moment-matrix}, and $N_c,N_t,N_v$ its Cramer numerators.
Define
\begin{align}
 U&=x(\Delta+CN_c+DN_v),\nonumber\\
 W&=(1+x+y)\Delta+(A+xC)N_c+(B+yF)N_t+(xD+yG)N_v,\nonumber\\
 V&=-2x(N_c+C\Delta+DN_t)+3y(N_v+G\Delta+FN_c).
 \label{eq:UVW}
\end{align}
Then
\begin{align}
 K/s&=W/(2\Delta),\quad K_M/s=U/(2\Delta),\quad J_M/s=V/(4\Delta),\nonumber\\
 \rho&=U/W,\qquad h=V/(2W).
 \label{eq:ratios}
\end{align}
\begin{proof}
The algebraic part establishes
\begin{equation}
 \Delta>0,\quad W>0,\quad \rho_x>0,\quad
 \det\frac{\partial(\rho,h)}{\partial(x,y)}<0\qquad (x,y>0).
 \label{eq:signs}
\end{equation}
At the true hyperbolic-tangent constants in \eqref{eq:ab},
all nonzero coefficients of $\Delta$, $W$ and $U_xW-UW_x$ are strictly positive.
The reduced Jacobian numerator
\begin{align}
 {\cal J}={}&W(U_xV_y-U_yV_x)+V(U_yW_x-U_xW_y)\nonumber\\
 &+U(V_xW_y-V_yW_x)
 \label{eq:jac}
\end{align}
has strictly negative coefficients.
The four polynomials have $7$, $12$, $24$ and $31$ nonzero monomials.
Exact polynomial arithmetic constructs their coefficients; outward interval evaluation at the true constants verifies the signs.
The supplementary material supplies coefficient enclosures and reproducible definitions.
The quotient rule gives
$\rho_x=(U_xW-UW_x)/W^2$ and
$\det\partial(\rho,h)/\partial(x,y)={\cal J}/(2W^3)$.

To obtain global identification, fix $y>0$.
All fixed Fermi factors lie strictly between zero and one on the finite state space.
There are constants $a_r,b_r>0$ with
$a_r\gamma_r\le K_r\le b_r\gamma_r$, uniformly over stationary states.
Thus $\rho(x,y)\to0$ as $x\to0$ and $\rho(x,y)\to1$ as $x\to\infty$.
Together with $\rho_x>0$, this implies that for every $\rho_0\in(0,1)$ and every $y>0$ there is exactly one $x=X(\rho_0,y)$.
This smooth level set covers the entire positive $y$ axis.
Along it,
\begin{equation}
 \frac{\dd h}{\dd y}\bigg|_{\rho=\rho_0}
 =\frac{\rho_xh_y-\rho_yh_x}{\rho_x}<0 .
 \label{eq:fiber}
\end{equation}
Consequently two points with the same $(\rho,h)$ have the same $y$ and then the same $x$.
This excludes distant inverse branches.
Finally,
\begin{equation}
 s=2K\Delta(x,y)/W(x,y),\qquad g=sx,\qquad e=sy
 \label{eq:scale}
\end{equation}
restores all attempt rates.
The unique stationary distribution fixes \eqref{eq:information}.
\end{proof}
The proof also supplies an inverse.
For a trial $y$, solve the strictly increasing equation $\rho(x,y)=\rho_0$ for $x$.
The resulting $h(X(\rho_0,y),y)$ is strictly decreasing, so a second one-dimensional bracketed solve finds $y$ for data in the model's image.
Equation~\eqref{eq:scale} restores the scale.

\begin{proposition}[Reconstruction from three contact activities]
\label{prop:activities}
For \eqref{eq:H}--\eqref{eq:rates}, the map
$(s,g,e)\mapsto(K_S,K_M,K_E)$ is injective on $(0,\infty)^3$.
The three activity means uniquely determine the stationary distribution and $\ell_M$.
\end{proposition}
\begin{proof}
Set
\begin{equation}
 U_E=y(\Delta+FN_t+GN_v),\qquad \zeta=K_E/K=U_E/W .
 \label{eq:activity-extra}
\end{equation}
The reduced Jacobian numerator
\begin{align}
 {\cal J}_{\rm a}={}&W(U_x(U_E)_y-U_y(U_E)_x)\nonumber\\
 &+U_E(U_yW_x-U_xW_y)
 +U((U_E)_xW_y-(U_E)_yW_x)
 \label{eq:activity-jacobian}
\end{align}
has 37 nonzero coefficients, all strictly positive at the true calibrated constants.
The exact definitions and outward interval certificate are supplied in Online Resources~1 and~2.
Thus $\det\partial(\rho,\zeta)/\partial(x,y)={\cal J}_{\rm a}/W^3>0$.
On every complete $\rho$ level set constructed in Theorem~\ref{thm:global},
$\dd\zeta/\dd y|_\rho=({\cal J}_{\rm a}/W^3)/\rho_x>0$.
The ratios $(\rho,\zeta)$ therefore determine $x,y$ uniquely.
The measured sum $K=K_S+K_M+K_E$ restores the rates through \eqref{eq:scale}.
\end{proof}
The sum is computed from the same three activity means.
When all contact labels are resolved, their counts provide a complete reconstruction route.
When the retained electrical record supplies $K,K_M$ and a separate heat mean, Theorem~\ref{thm:global} provides the corresponding route.

\begin{corollary}[Local calibration robustness of activity identification]
\label{cor:local-calibration}
There is an open neighborhood $\mathcal N$ of
$\vartheta_0=(2,1,3,6/5,1,7/2)$ such that, at every fixed and known $\vartheta\in\mathcal N$, the three contact activities globally identify all positive attempt rates.
Here $\vartheta=(J_{SM},J_{SE},J_{ME},T_S,T_M,T_E)$ and
$H_\vartheta=(J_{SM}\sigma_S\sigma_M+J_{SE}\sigma_S\sigma_E+J_{ME}\sigma_M\sigma_E)/4$.
The one-site energies remain compensated, and reservoir assignments, common zero chemical potential and state-independent Fermi attempts are retained.
\end{corollary}
\begin{proof}
Before substituting the nominal calibration, the polynomials $\Delta$, $W$, $U_xW-UW_x$ and $\mathcal J_{\rm a}$ have respectively $7,12,24,37$ nonzero monomials in $x,y$.
These are their complete formal supports in $\mathbb Q[A,B,C,D,F,G][x,y]$.
All $80$ coefficients are strictly positive at $\vartheta_0$ and depend continuously on the six physical calibration parameters.
They remain positive in a common open neighborhood, which can be chosen inside the positive-temperature domain.
At each fixed calibration there, the finite set of Fermi factors remains strictly between zero and one.
The activity bounds used in Theorem~\ref{thm:global} therefore still give $\rho\to0,1$ as $x\to0,\infty$ at fixed $y>0$.
Every $\rho$ level set remains complete, $\rho_x>0$, and $\zeta$ increases strictly along it because $\mathcal J_{\rm a}>0$.
The proof of Proposition~\ref{prop:activities} and scale restoration then apply throughout the positive-rate domain.
\end{proof}
This is an existence neighborhood for fixed known calibration; its size is not quantified.

\begin{remark}[Number of continuous scalar readouts]
\label{rem:minimal-readouts}
For three independently unknown absolute rates in $(0,\infty)^3$, at least three continuous real-valued readouts are necessary for full identification.
Theorem~\ref{thm:global} and Proposition~\ref{prop:activities} attain this number.
To see the lower bound, suppose a continuous injection into $\mathbb R^m$ existed with $m<3$, and compose it with the coordinate embedding into $\mathbb R^3$.
By invariance of domain, a continuous injection from an open subset of $\mathbb{R}^3$ into $\mathbb{R}^3$ has open image \cite{Brouwer1911}.
The composed image lies in a proper linear subspace with empty interior, a contradiction.
The full three-dimensional domain and complete rate recovery are essential to this argument; the sign-only task below has a different observation requirement.
\end{remark}

\section{What the selected contact activity resolves}
\label{sec:ambiguity}
Table~\ref{tab:pair} shows two positive-rate settings with the same three mean heat currents and total activity.
Every single-site mean occupation is $1/2$, while $\ell_M$ has opposite signs.
The exact settings are defined by the continuous root construction and verified brackets in the supplementary material; displayed rates are rounded.

\begin{table}[ht]
\centering
\caption{Matched heat means and total jump activity.
Rates, activities and information contributions use one fixed time unit.
Exact matching is supplied by the underlying construction.}
\label{tab:pair}
\begin{tabular}{lrr}
\toprule
 & A & B\\
\midrule
$s$ & $0.1000000000$ & $0.0006674795935$\\
$g$ & $0.05798235740$ & $0.2080009271$\\
$e$ & $0.02000000000$ & $0.01600759513$\\
$K$ & $0.07247343088$ & $0.07247343088$\\
$J_S$ & $0.000007921871452$ & $0.000007921871452$\\
$J_M$ & $-0.003968857597$ & $-0.003968857597$\\
$J_E$ & $0.003960935726$ & $0.003960935726$\\
$K_M$ & $0.01916069710$ & $0.06505042507$\\
$\ell_M$ & $-3.116373792\times10^{-6}$ & $2.101445481\times10^{-6}$\\
\bottomrule
\end{tabular}
\end{table}
A rule using only these heat means, $K$ and individual occupations cannot determine the sign throughout this family.
The distinction lies in how jumps are allocated among contacts.
The actual $M$ count retains information discarded by the total count.
Theorem~\ref{thm:global} proves that this extra mean closes the ambiguity over all positive rates.
The other heat means can then serve as consistency checks.

\subsection{Readout choice and relative conditioning}
Let $\bm\gamma=(s,g,e)$ and let $\bm q$ be either complete readout vector.
At a setting with nonzero $q_i$, define the dimensionless response matrix
\begin{equation}
 \mathsf R_{ij}=\frac{\gamma_j}{q_i}
                   \frac{\partial q_i}{\partial\gamma_j},\qquad
 \kappa_2(\mathsf R)=\frac{\sigma_{\max}(\mathsf R)}{\sigma_{\min}(\mathsf R)} .
 \label{eq:relative-condition}
\end{equation}
For the heat component, this is the derivative of $\log|J_M|$.
Table~\ref{tab:condition} uses the same fixed electrostatic model and the same settings as Table~\ref{tab:pair}.
Stationary linear response of the full eight-state generator, checked against centered log-rate differences, gives the entries.

\begin{table}[ht]
\centering
\caption{Spectral matrix condition numbers in relative coordinates.
These quantify the anisotropy of the local inverse for the declared readouts.}
\label{tab:condition}
\begin{tabular}{lrr}
\toprule
Readout vector $\bm q$ & A & B\\
\midrule
$(K,K_M,J_M)$ & $2.2231$ & $464.3265$\\
$(K_S,K_M,K_E)$ & $1.0925$ & $1.0315$\\
\bottomrule
\end{tabular}
\end{table}
At B, retaining each contact count makes the inverse substantially better conditioned.
For a small relative perturbation, the actual local rate response is
$\delta\bm\gamma/\bm\gamma=\mathsf R^{-1}(\delta\bm q/\bm q)+O(\|\delta\bm q/\bm q\|^2)$,
where division is componentwise.
Its absolute amplification in these relative coordinates is governed by $\|\mathsf R^{-1}\|$, while $\kappa_2$ compares the largest and smallest response directions.
Acquisition precision also depends on contact activity and the joint count covariance at the available recording time.
In particular, the rare $S$ events at B require a sufficiently long record for a precise relative estimate of $K_S$.
For choosing an experiment, the count response, statistical covariance and full calibration and recording cycle enter together.

\section{Direct decisions about the information contribution}
\label{sec:direction}
Recovering all rates and deciding the sign of a contact's pair-information contribution impose different observation requirements.
In the calibrated circuit, a substantial part of the positive-rate domain admits a sign decision from $K$ and $K_M$ alone.

Define $P_j=\Delta j/s=-x(N_c+C\Delta+DN_t)$.
Its exact factorization is
\begin{equation}
 P_j=x[-a_1xy-a_2x+a_3y^2+a_4y],\qquad a_i>0.
 \label{eq:jfactor}
\end{equation}
Approximate values are
\begin{align*}
 (a_1,a_2)&\simeq(0.0123086504,0.0350043914),\\
 (a_3,a_4)&\simeq(0.0426075674,0.1012784375).
\end{align*}
Equation~\eqref{eq:jfactor} defines the coefficients exactly.
The four-monomial form of $P_j$ is an identity in $\mathbb Q[A,B,C,D,F,G][x,y]$, so it is retained as the pair-coupling energies and reservoir temperatures vary, with the one-site energy terms kept compensated.
The strict coefficient signs used in the direction criterion are certified for \eqref{eq:H}.
Put
\begin{align}
 x_0(y)&=\frac{y(a_3y+a_4)}{a_1y+a_2},\nonumber\\
 R(y)&=\rho(x_0(y),y),\qquad Z(y)=h(x_0(y),y).
 \label{eq:zero-curve}
\end{align}

\begin{theorem}[Sign from aggregate charge counts]
\label{thm:direction}
For the model of Theorem~\ref{thm:global}, $R$ increases strictly from $0$ to
\begin{equation}
 \rho_* =\lim_{y\to\infty}R(y)\simeq0.71558552,
 \label{eq:rhostar}
\end{equation}
and $Z$ decreases strictly.
For $0<\rho<\rho_*$, define $h_{\rm c}(\rho)=Z(R^{-1}(\rho))$.
At every model-compatible readout,
\begin{equation}
 \operatorname{sgn}\ell_M=
 \begin{cases}
  +1,&\rho\ge\rho_*,\\
  \operatorname{sgn}[h-h_{\rm c}(\rho)],&0<\rho<\rho_*.
 \end{cases}
 \label{eq:direct-sign}
\end{equation}
The threshold is sharp for guaranteeing a positive contribution at every compatible heat mean: every $0<\rho<\rho_*$ admits rate settings with either sign.
\end{theorem}
\begin{proof}
The seven coefficients of $N_c$ are negative, so $-1<c<0$ throughout the positive-rate domain.
Equations~\eqref{eq:information} and \eqref{eq:jfactor} then give $\ell_M>0$ exactly when $x>x_0(y)$.
Substitute \eqref{eq:zero-curve} in $U/W$ and $V/(2W)$, multiply by $(a_1y+a_2)^3$ and cancel the common factor $y$.
Write the resulting polynomials as $R=P/N$ and $Z=Q/(2N)$.
All seven coefficients of $N$ are positive.
The eleven nonzero coefficients of $P'N-PN'$ are positive; the eleven of $Q'N-QN'$ are negative.
The supplementary material gives reproducible definitions and outward interval enclosures.
The limits at $0$ and infinity give \eqref{eq:rhostar}.
For a fixed $\rho$, $\rho_x>0$ makes $x>x_0(y)$ equivalent to $\rho>R(y)$.
The complete level set in Theorem~\ref{thm:global} crosses $x_0$ once when $\rho<\rho_*$, and $h$ decreases along it.
This proves the second line and sharpness.
For $\rho\ge\rho_*$, $R(y)<\rho_*$ at every finite $y$, proving the first line.
\end{proof}

The curve in Fig.~\ref{fig:direction} is a direct decision boundary for measurements.
Suppose a simultaneous mean box gives a covering ratio rectangle
$[\rho_-,\rho_+]\times[h_-,h_+]$, using a strictly positive lower bound on $K$.
The following sufficient rules retain the box's simultaneous coverage:
\begin{align}
 \rho_-\ge\rho_* &\ \Longrightarrow\ \ell_M>0,\nonumber\\
 0<\rho_-<\rho_*,\quad h_->h_{\rm c}(\rho_-)
   &\ \Longrightarrow\ \ell_M>0,\label{eq:direct-box}\\
 0<\rho_+<\rho_*,\quad h_+<h_{\rm c}(\rho_+)
   &\ \Longrightarrow\ \ell_M<0.\nonumber
\end{align}
These rules use the monotonicity of $h_{\rm c}$.
A zero lower endpoint for $\rho$ is handled by the other applicable rules or a refined observation box.

The same method accommodates a specified uncertainty in the electrostatic calibration.
Let
$H_\vartheta=(J_{SM}\sigma_S\sigma_M+J_{SE}\sigma_S\sigma_E+
J_{ME}\sigma_M\sigma_E)/4$, and write
$\vartheta=(J_{SM},J_{SE},J_{ME},T_S,T_M,T_E)$.
\begin{proposition}[A uniform calibration allowance]
\label{prop:calibration}
Suppose $|\vartheta_i/\vartheta_{0,i}-1|\le10^{-3}$ for all six components, with
$\vartheta_0=(2,1,3,6/5,1,7/2)$.
For the compensated pair-energy model $H_\vartheta$, common zero chemical potential, fixed reservoir labels and the positive state-independent Fermi attempts of \eqref{eq:rates},
\begin{equation}
 K_M/K\ge0.82\quad\Longrightarrow\quad \ell_M>0
 \label{eq:calibration-threshold}
\end{equation}
throughout this calibration box.
\end{proposition}
\begin{proof}
Across the box, coefficient enclosures give $\Delta>0$, $N_c<0$, $W>0$, $a_i>0$ and $\rho_x>0$.
For the corresponding zero curve $R=P/N$, $N$ and $0.82N-P$ have positive coefficients.
Thus $R(y)<0.82$ for every $y>0$.
A nonpositive $\ell_M$ would require $x\le x_0(y)$ and hence $\rho\le R(y)<0.82$.
The supplementary material supplies the uniform coefficient bounds.
\end{proof}
The value $0.82$ is a conservative sufficient threshold for the declared six-parameter box.

For setting B in Table~\ref{tab:pair}, $\rho_B=0.89757617769500\ldots$.
With the nominal calibration fixed, simultaneous $\pm10\%$ errors in $K$ and $K_M$ still give
$\rho_-\ge\rho_B(0.9/1.1)>0.73438>\rho_*$.
With the calibration box of Proposition~\ref{prop:calibration}, simultaneous $\pm4\%$ errors give
$\rho_-\ge\rho_B(0.96/1.04)>0.82853>0.82$.
These allowances concern the two corrected mean readouts; the information contribution's sign is then fixed.
A quantitative rate reconstruction uses the three-mean inverse below.

\begin{figure}[H]
 \centering
 \includegraphics[width=\textwidth]{Figure_2.pdf}
 \caption{Sign decisions for the calibrated charge circuit.
 Top: the zero-contribution curve for model-compatible ratios and the matched settings A and B; the inset resolves setting A relative to the boundary.
 Bottom: covering activity-ratio intervals for B from simultaneous relative mean-error boxes.
 The green dashed threshold uses the nominal calibration; the blue dotted bound allows each of the six charging-energy/temperature parameters to vary by $\pm0.1\%$.
 The bars describe sufficient mean-error inputs to the test.}
 \label{fig:direction}
\end{figure}

\section{Rate enclosures from uncertain means}
\label{sec:error}
For a quantitative reconstruction, supply measured means with simultaneous intervals:
\begin{equation}
 (K,K_M,J_M)\in I_K\times I_M\times I_J,\qquad \inf I_K>0,\qquad
 Y=(I_M/I_K)\times(I_J/I_K).
 \label{eq:errorbox}
\end{equation}
The rectangle $Y$ encloses both ratios, including correlated estimates.
Put $z=(\log x,\log y)$ and $f(z)=(\rho,h)$.
A standard interval-contraction argument now uses the global inverse.

\begin{proposition}[A sign certificate for a simultaneous mean box]
\label{prop:error}
Let $X$ be a closed rectangular log-rate box with center $z_0$, and $C$ a fixed real $2\times2$ matrix.
Let an interval matrix $ {\cal B}$ enclose $I-CDf(z)$ for every $z\in X$.
If
\begin{align}
 z_0-C(f(z_0)-Y)+{\cal B}(X-z_0)&\subset\operatorname{int}X,
 \label{eq:inclusion}\\
 \sup_{B\in{\cal B}}\|B\|_\infty&<1,
 \label{eq:contraction}
\end{align}
every positive rate setting compatible with \eqref{eq:errorbox} has its log-rate ratios in $X$.
A strict-sign enclosure of
\begin{equation}
 \frac{I_K}{K_{\rm sh}(X)}\,\atanh(c(X))\,j_{\rm sh}(X)
 \label{eq:ellbox}
\end{equation}
certifies that sign for all compatible settings.
Here $K_{\rm sh}=K/s$ and $j_{\rm sh}=j/s$, with $K_{\rm sh}>0$ and $|c|<1$ on $X$.
\end{proposition}
\begin{proof}
For each $\theta\in Y$, $T_\theta(z)=z-C(f(z)-\theta)$ maps $X$ into itself by the mean-value formula and \eqref{eq:inclusion}, and is a contraction by \eqref{eq:contraction}.
It has a unique fixed point.
The strict contraction also implies that $C$ is nonsingular, so the fixed point solves $f(z)=\theta$.
Theorem~\ref{thm:global} excludes another positive-rate solution outside $X$.
Every compatible raw triple maps into $Y$, and scale restoration gives \eqref{eq:ellbox}.
\end{proof}

For a planning calculation, center the raw intervals on the means in Table~\ref{tab:pair}, with half-width $\delta$ times each mean's magnitude.
Verified arithmetic gives Table~\ref{tab:error}.
The two strict-sign rows also pass an independent whole-box reconstruction.
These are sufficient inverse-enclosure budgets for the stored benchmark mean centers.

\begin{table}[ht]
\centering
\caption{Whole-inverse certificates for simultaneous componentwise relative mean errors.
Outward-widened $\ell_M$ intervals are in $10^{-6}$ nats per time unit.
``Not certified'' refers to the tested inverse-enclosure procedure.
For B at $0.003\%$, the direct activity-threshold test still certifies a positive contribution: its covering ratio has lower endpoint greater than $0.89752232>\rho_*$.}
\label{tab:error}
\begin{tabular}{lcll}
\toprule
Setting & $\delta$ & $\ell_M/10^{-6}$ enclosure & \shortstack[l]{Inverse-enclosure\\result}\\
\midrule
A & $0.1\%$ & $[-6.096,-0.155]$ & Negative\\
B & $0.001\%$ & $[2.074,2.129]$ & Positive\\
A & $0.3\%$ & $[-12.688,6.396]$ & Not certified\\
B & $0.003\%$ & Inverse inclusion fails & Not certified\\
\bottomrule
\end{tabular}
\end{table}

If the raw box covers the true mean triple with probability at least $1-\alpha$, the probability of returning an incorrect certified sign is at most $\alpha$.
This probability guarantee requires joint coverage of the mean intervals or a valid allocation of component failure probabilities.
Systematic corrections, drift and finite-record errors enter the raw mean bounds.
The fixed energy, temperatures and contact model specify the calibration under which the inverse is evaluated.

Operating-point dependence is intrinsic.
The supplementary material verifies a simple zero of $j$ along a positive-rate path.
Nearby, $c<0$ and all three observed means are nonzero.
Rescaling the common rate keeps $K$ fixed.
On opposite sides of the zero, $\ell_M$ has opposite signs while the observed triples can be arbitrarily close.
Hence no uniform positive absolute or componentwise-relative error tolerance certifies the sign throughout the positive rate domain.
A local certificate supplies an appropriate tolerance at a declared operating point.

\section{Measuring the charge-motion summaries}
\label{sec:use}
The calibrated electrostatic energy links neighboring charges to transition energies.
The observations determine the kinetic realization of this interaction and the associated exchange of pair information.
A measurement protocol first establishes the charging energy, reservoir settings and contact labels, then retains counts of jumps in both directions over a common observation window.
The total count and its $M$-contact subset give $K$ and $K_M$.
A corrected activity fraction meeting the positive threshold in \eqref{eq:direct-sign} or \eqref{eq:calibration-threshold} certifies a positive contact contribution from these counts alone.
For the nominal calibration and $0<\rho<\rho_*$, retain $J_M$ to compare $h$ with $h_{\rm c}(\rho)$.
Theorem~\ref{thm:global} recovers the full rate shape and time scale for every positive-rate setting of this nominal model.
The remaining heat means and charge correlations then provide consistency checks.

Finite detector response modifies measured switching statistics \cite{Naaman2006}.
For sampled charge-state trajectories, the measurement bounds can be carried explicitly into the direction test.
Let $\delta\tau>0$ be the frame interval, $\nu_r$ calibrated upper bounds on the instantaneous contact rates, and $\epsilon_r$ uniform per-frame, per-bit misclassification-probability bounds.
The clean endpoint-change mean $\kappa_r$ satisfies
\begin{equation}
 0\le K_r-\kappa_r\le b_r
 =\nu_r-\frac{1-\exp(-2\nu_r\delta\tau)}{2\delta\tau}
 \le\nu_r^2\delta\tau .
 \label{eq:missed}
\end{equation}
Arbitrarily correlated label errors change this mean by at most
$\beta_r=2\epsilon_r/\delta\tau$.
The supplementary material derives these mean-bias bounds and the analogous bound for a specified endpoint heat estimator.

Write $K_O=K_S+K_E$.
Suppose $[m_-,m_+]$ and $[o_-,o_+]$ jointly cover the means of the labeled $M$ and non-$M$ endpoint-change records.
For a valid positive-direction threshold $\theta$, take
\begin{equation}
 M_-=(m_--\beta_M)_+,\qquad
 O_+=o_++\beta_S+\beta_E+b_S+b_E .
 \label{eq:physical-count-bounds}
\end{equation}
Here $(z)_+=\max(z,0)$.
Then
\begin{equation}
 (1-\theta)M_--\theta O_+>0
 \quad\Longrightarrow\quad K_M/K>\theta .
 \label{eq:count-test}
\end{equation}
Here $\theta=\rho_*$ for the nominal model, or $0.82$ for the calibration box.
Missed $M$ events make this lower test conservative; correcting possible missed non-$M$ events controls an inflated $M$ fraction.
If the input mean intervals have simultaneous coverage $1-\alpha$, with valid calibration bounds, the probability of returning an erroneous positive decision is at most $\alpha$.
Calibration failure probabilities can be added to that budget.
The statistical method used to construct the input intervals must account for temporal dependence and any drift allowed by the observation model.
The supplied per-frame error bounds provide the systematic mean correction in \eqref{eq:physical-count-bounds}.
The coverage guarantee additionally depends on the statistical method and its assumptions about temporal dependence and initialization or stationarity.

Calibration data test the Fermi model in each neighboring charge configuration through $w_r^{\rm in}+w_r^{\rm out}=\gamma_r$ and $w_r^{\rm in}/w_r^{\rm out}=\exp[-\Delta H_r/T_r]$, where $\Delta H_r$ is the entry energy increment.
State-resolved rate calibration supplies the rate caps, while detector calibration supplies the label-error bounds.
The coupling energies, reservoir temperatures and contact labels specify the model; the caps $\nu_r$ bound possible jump rates, and $\epsilon_r$ bounds detector misclassification at the chosen sampling settings.
The current record supplies the means and intervals used for inference.
These model checks, prior rate caps and detector calibrations are distinct from supplying the exact contact rates at the working point being reconstructed.
If $J_M$ is measured calorimetrically, contact activity supplies a separate kinetic summary; if it is calculated from a joint charge-state trajectory, the contact counts are already available for the count-only reconstruction.
For the sign alone, measurements meeting \eqref{eq:count-test} directly certify a positive contact contribution from the two activity means.
The frame model and systematic error bounds must be calibrated at the acquisition settings used for the experiment.

\section{Discussion}
The result concerns which summaries of a joint charge-state trajectory are sufficient.
Here the retained statistics are three ordinary stationary means, and the calibrated three-parameter Fermi family makes their global sufficiency provable by complete level-set monotonicity.
The same physical family admits either the heat-and-activity readout or the three contact activities, with different local relative sensitivities at the tested settings.
The matched settings isolate the kinetic distinction lost by retaining only total activity and heat means: the distribution of jumps across contacts.
The two-activity threshold identifies a region where the sign of the selected contact's pair-mutual-information contribution follows from fewer retained means.
The required calibration, temporal coverage and detector-bias bounds specify how these retained means connect to a measured trajectory.

The model calibration fixes each reservoir label and heat increment.
Reservoir-resolved records can carry information beyond a state generator when channel assignments vary \cite{Tian2026}.
Additional heat-current and charge-correlation measurements provide consistency checks on the reconstructed model.

\section{Conclusion}
For a specified capacitively coupled three-site circuit, total jump activity, one contact's activity and its mean heat current globally identify all positive constant Fermi attempt rates.
The three contact activities provide a second globally sufficient readout and a substantially better-conditioned inverse at the two examined settings.
A matched construction shows why heat means and total activity leave the selected contact's information contribution ambiguous.
The extra contact activity resolves that ambiguity, and a verified inverse converts simultaneous mean-error bounds into a reliable sign decision.
A direct boundary separately determines the sign from the mean ratios; above its sharp nominal threshold, two activity means suffice.
The calibration-box guarantee and sampled-record bounds provide explicit conditions for using this direction test.
These observation conditions connect electrostatic interaction and charge motion to a specified contact contribution to pair mutual information.

\section*{Computational methods and AI assistance}
OpenAI GPT-6.1 and Anthropic Claude 5.5 assisted with code preparation, mathematical checks and literature triage.
ChatGPT and Codex provided the GPT interface.
PaperQA with DeepSeek Flash was used to check literature attribution against public source texts.
The verification scripts, exact inputs and saved results are supplied in Online Resource~2.

\paragraph{Supplementary information.}
Online Resource~1 contains the moment reduction, global identification proofs, coefficient enclosures, matched-mean construction, inverse error bounds, direct direction boundary, uniform calibration proof and sampled-record error bounds.
Online Resource~2 supplies the exact polynomial inputs, binary interval endpoints, inverse centers and preconditioners, eight calibration subboxes, verification scripts and saved numerical results.

\section*{Statements and Declarations}
\paragraph{Funding.} This research received no external funding.
\paragraph{Competing interests.} The author declares no competing interests.
\paragraph{Data and code availability.}
The model and proof definitions are given in the article and Online Resource~1.
The input records, computer-algebra and interval certificates, numerical results and executable verification scripts are supplied in Online Resource~2.
Online Resource~2 (\texttt{Online\_Resource\_2.zip}) is publicly archived at Zenodo: \url{https://doi.org/10.5281/zenodo.24222558}.
\paragraph{Author contributions.}
R.D. directed the study and the preparation and revision of the manuscript.
AI assistance is described below.
\section*{Declaration of generative AI and AI-assisted technologies in the manuscript preparation process}
OpenAI GPT-6.1 and Anthropic Claude 5.5 assisted with drafting and revising the manuscript.
The author directs the study and manuscript preparation and takes responsibility for the final content, accuracy and references.
\clearpage
\begingroup
\setcounter{section}{0}
\setcounter{subsection}{0}
\setcounter{subsubsection}{0}
\setcounter{equation}{0}
\setcounter{table}{0}
\setcounter{figure}{0}
\renewcommand{\thesection}{S\arabic{section}}
\renewcommand{\theHsection}{sup.\arabic{section}}
\renewcommand{\theHsubsection}{\theHsection.\arabic{subsection}}
\renewcommand{\theHtable}{sup.\arabic{table}}
\renewcommand{\theHfigure}{sup.\arabic{figure}}
\renewcommand{\theHequation}{sup.\arabic{equation}}
\renewcommand{\theHtable}{sup.\arabic{table}}\renewcommand{\theHfigure}{sup.\arabic{figure}}

\begin{center}{\Large\bfseries Supplementary material: Three mean readouts identify charge dynamics in a capacitively coupled circuit\par}\vskip1em Rongzhen Dai\par Independent Researcher, Yangzhou, Jiangsu, China\par\texttt{dairongzhen3@gmail.com}\par ORCID: 0009-0005-7165-0080\end{center}

\section{Moment reduction and contact information contributions}
Physical time is denoted by $\tau$; $t$ below denotes the stationary $S,E$ correlation.
The model has $\sigma_r=2n_r-1$, $H=(2\sigma_S\sigma_M+\sigma_S\sigma_E+3\sigma_M\sigma_E)/4$ and temperatures $(6/5,1,7/2)$.
Flipping $S$ changes the energy by $-\sigma_S(2\sigma_M+\sigma_E)/2$.
Its Fermi rate is
\begin{equation}
 w_S=\frac{s}{2}[1+\sigma_S(A\sigma_M+B\sigma_E)] .
 \label{sup:eq:rate-expansion}
\end{equation}
The other expansions use $(C,D)$ at $M$ and $(F,G)$ at $E$.
They follow from
\[
 \tanh[(j\sigma_1+k\sigma_2)/(4T)]
 =a(j,k,T)\sigma_1+b(j,k,T)\sigma_2 ,
\]
where $a=[\tanh((j+k)/(4T))+\tanh((j-k)/(4T))]/2$ and
$b=[\tanh((j+k)/(4T))-\tanh((j-k)/(4T))]/2$.
As in the article,
\begin{align*}
 A&=a(2,1,6/5),& B&=b(2,1,6/5),\\
 C&=a(2,3,1),& D&=b(2,3,1),\\
 F&=a(1,3,7/2),& G&=b(1,3,7/2).
\end{align*}

Global complementation makes odd stationary moments zero.
The expansion of a distribution on three binary spins gives
$p=(1+c\sigma_S\sigma_M+t\sigma_S\sigma_E+v\sigma_M\sigma_E)/8$.
Contact generators applied to pair products give
\begin{align}
 L_S c&=-s(c+A+Bv),& L_M c&=-g(c+C+Dt),\nonumber\\
 L_S t&=-s(t+B+Av),& L_E t&=-e(t+F+Gc),\nonumber\\
 L_M v&=-g(v+D+Ct),& L_E v&=-e(v+G+Fc).
 \label{sup:eq:contact-moments}
\end{align}
Here $L_rc$ abbreviates the expectation of $L_r(\sigma_S\sigma_M)$ and likewise for the other products.
Zero total derivative of each pair gives the article's moment system.
Putting $j=L_Mc$, $k=L_Et$, $l=L_Ev$ and using $J_r=\E L_rH$ gives
$J_S=(-2j-k)/4$, $J_M=(2j-3l)/4$, $J_E=(k+3l)/4$.
Averaging the rates gives
\begin{equation}
 K_S=\frac{s}{2}(1+Ac+Bt),\quad K_M=\frac{g}{2}(1+Cc+Dv),\quad
 K_E=\frac{e}{2}(1+Ft+Gv).
\end{equation}
The pair marginal is $(1+c\sigma_S\sigma_M)/4$ and
\[
 I(c)=\frac{1+c}{2}\log(1+c)+\frac{1-c}{2}\log(1-c),\qquad I'(c)=\atanh(c).
\]
Each contact contribution preserves zero individual spin means.
Hence $\ell_M=\atanh(c)j$, and stationarity gives $\ell_S+\ell_M=0$.

\section{Exact polynomials and certified coefficient signs at the calibrated parameters}
For $s=1$, $x=g/s$ and $y=e/s$, define
\begin{equation}
 M=\begin{pmatrix}1+x&xD&B\\yG&1+y&A\\yF&xC&x+y\end{pmatrix},
 \qquad b_0=\begin{pmatrix}-A-xC\\-B-yF\\-xD-yG\end{pmatrix}.
\end{equation}
Write $\Delta=\det M$ and let $N_c,N_t,N_v$ be its Cramer numerators.
Define
\begin{align}
 U&=x(\Delta+CN_c+DN_v),\nonumber\\
 W&=(1+x+y)\Delta+(A+xC)N_c+(B+yF)N_t+(xD+yG)N_v,\nonumber\\
 V&=-2x(N_c+C\Delta+DN_t)+3y(N_v+G\Delta+FN_c),\\
 R_x&=U_xW-UW_x,\nonumber\\
 {\cal J}&=W(U_xV_y-U_yV_x)+V(U_yW_x-U_xW_y)\nonumber\\
 &\hspace{8mm}+U(V_xW_y-V_yW_x).
\end{align}
These belong to the exact nested ring $\mathbb Q[A,B,C,D,F,G][x,y]$.
Symbolic cancellation precedes interval evaluation.
The un-reduced quotient-rule numerator is exactly $W{\cal J}$.

A 90-decimal-digit interval evaluation uses true constants through
$\tanh q=(\exp(2q)-1)/(\exp(2q)+1)$ at rational $q$.
Approximate values are
\begin{align*}
 A&=0.379985199153182846\ldots,& B&=0.174614523196199448\ldots,\\
 C&=0.301682488776901884\ldots,& D&=0.546601151180611013\ldots,\\
 F&=0.068146148279384947\ldots,& G&=0.210039342046317493\ldots .
\end{align*}
The tables below outward-round the saved binary-endpoint certificate.
For each polynomial $P$, row $(i,j)$ encloses its coefficient $[x^iy^j]P$.
Only nonzero exact coefficients appear.
Their signs establish the article's inequalities for all $x,y>0$.
\begin{longtable}{rrrr}
\caption{Coefficients of $\Delta$.}\\
\toprule $i$ & $j$ & Lower coefficient bound & Upper coefficient bound\\\midrule
\endfirsthead
\multicolumn{4}{c}{Coefficient bounds (continued)}\\
\toprule $i$ & $j$ & Lower bound & Upper bound\\\midrule
\endhead
\bottomrule\endfoot
0 & 1 & $9.880\times10^{-1}$ & $9.883\times10^{-1}$\\
0 & 2 & $9.880\times10^{-1}$ & $9.883\times10^{-1}$\\
1 & 0 & $8.852\times10^{-1}$ & $8.855\times10^{-1}$\\
1 & 1 & $2.024\times10^{0}$ & $2.027\times10^{0}$\\
1 & 2 & $8.850\times10^{-1}$ & $8.853\times10^{-1}$\\
2 & 0 & $8.852\times10^{-1}$ & $8.855\times10^{-1}$\\
2 & 1 & $8.850\times10^{-1}$ & $8.853\times10^{-1}$\\
\end{longtable}

\begin{longtable}{rrrr}
\caption{Coefficients of $W$.}\\
\toprule $i$ & $j$ & Lower coefficient bound & Upper coefficient bound\\\midrule
\endfirsthead
\multicolumn{4}{c}{Coefficient bounds (continued)}\\
\toprule $i$ & $j$ & Lower bound & Upper bound\\\midrule
\endhead
\bottomrule\endfoot
0 & 1 & $8.396\times10^{-1}$ & $8.399\times10^{-1}$\\
0 & 2 & $1.799\times10^{0}$ & $1.802\times10^{0}$\\
0 & 3 & $9.496\times10^{-1}$ & $9.499\times10^{-1}$\\
1 & 0 & $7.959\times10^{-1}$ & $7.962\times10^{-1}$\\
1 & 1 & $3.368\times10^{0}$ & $3.371\times10^{0}$\\
1 & 2 & $3.427\times10^{0}$ & $3.430\times10^{0}$\\
1 & 3 & $8.494\times10^{-1}$ & $8.497\times10^{-1}$\\
2 & 0 & $1.321\times10^{0}$ & $1.324\times10^{0}$\\
2 & 1 & $3.021\times10^{0}$ & $3.024\times10^{0}$\\
2 & 2 & $1.496\times10^{0}$ & $1.499\times10^{0}$\\
3 & 0 & $5.292\times10^{-1}$ & $5.295\times10^{-1}$\\
3 & 1 & $5.416\times10^{-1}$ & $5.419\times10^{-1}$\\
\end{longtable}

\begin{longtable}{rrrr}
\caption{Coefficients of $R_x=U_xW-UW_x$.}\\
\toprule $i$ & $j$ & Lower coefficient bound & Upper coefficient bound\\\midrule
\endfirsthead
\multicolumn{4}{c}{Coefficient bounds (continued)}\\
\toprule $i$ & $j$ & Lower bound & Upper bound\\\midrule
\endhead
\bottomrule\endfoot
0 & 2 & $6.581\times10^{-1}$ & $6.584\times10^{-1}$\\
0 & 3 & $2.068\times10^{0}$ & $2.071\times10^{0}$\\
0 & 4 & $2.155\times10^{0}$ & $2.158\times10^{0}$\\
0 & 5 & $7.443\times10^{-1}$ & $7.446\times10^{-1}$\\
1 & 1 & $9.066\times10^{-1}$ & $9.069\times10^{-1}$\\
1 & 2 & $4.387\times10^{0}$ & $4.390\times10^{0}$\\
1 & 3 & $7.464\times10^{0}$ & $7.467\times10^{0}$\\
1 & 4 & $5.333\times10^{0}$ & $5.336\times10^{0}$\\
1 & 5 & $1.354\times10^{0}$ & $1.357\times10^{0}$\\
2 & 0 & $4.297\times10^{-1}$ & $4.300\times10^{-1}$\\
2 & 1 & $3.273\times10^{0}$ & $3.276\times10^{0}$\\
2 & 2 & $8.139\times10^{0}$ & $8.142\times10^{0}$\\
2 & 3 & $8.743\times10^{0}$ & $8.746\times10^{0}$\\
2 & 4 & $4.052\times10^{0}$ & $4.055\times10^{0}$\\
2 & 5 & $6.062\times10^{-1}$ & $6.065\times10^{-1}$\\
3 & 0 & $8.427\times10^{-1}$ & $8.430\times10^{-1}$\\
3 & 1 & $3.598\times10^{0}$ & $3.601\times10^{0}$\\
3 & 2 & $5.600\times10^{0}$ & $5.603\times10^{0}$\\
3 & 3 & $3.764\times10^{0}$ & $3.767\times10^{0}$\\
3 & 4 & $9.204\times10^{-1}$ & $9.207\times10^{-1}$\\
4 & 0 & $4.142\times10^{-1}$ & $4.145\times10^{-1}$\\
4 & 1 & $1.252\times10^{0}$ & $1.255\times10^{0}$\\
4 & 2 & $1.263\times10^{0}$ & $1.266\times10^{0}$\\
4 & 3 & $4.243\times10^{-1}$ & $4.246\times10^{-1}$\\
\end{longtable}

\begin{longtable}{rrrr}
\caption{Coefficients of the reduced Jacobian numerator $\mathcal J$.}\\
\toprule $i$ & $j$ & Lower coefficient bound & Upper coefficient bound\\\midrule
\endfirsthead
\multicolumn{4}{c}{Coefficient bounds (continued)}\\
\toprule $i$ & $j$ & Lower bound & Upper bound\\\midrule
\endhead
\bottomrule\endfoot
1 & 3 & $-1.413\times10^{-1}$ & $-1.410\times10^{-1}$\\
1 & 4 & $-3.029\times10^{-1}$ & $-3.026\times10^{-1}$\\
1 & 5 & $-1.598\times10^{-1}$ & $-1.595\times10^{-1}$\\
2 & 1 & $-3.043\times10^{-1}$ & $-3.040\times10^{-1}$\\
2 & 2 & $-1.206\times10^{0}$ & $-1.203\times10^{0}$\\
2 & 3 & $-2.021\times10^{0}$ & $-2.018\times10^{0}$\\
2 & 4 & $-1.633\times10^{0}$ & $-1.630\times10^{0}$\\
2 & 5 & $-5.367\times10^{-1}$ & $-5.364\times10^{-1}$\\
2 & 6 & $-3.350\times10^{-2}$ & $-3.347\times10^{-2}$\\
3 & 0 & $-2.885\times10^{-1}$ & $-2.882\times10^{-1}$\\
3 & 1 & $-2.114\times10^{0}$ & $-2.111\times10^{0}$\\
3 & 2 & $-5.180\times10^{0}$ & $-5.177\times10^{0}$\\
3 & 3 & $-5.657\times10^{0}$ & $-5.654\times10^{0}$\\
3 & 4 & $-2.777\times10^{0}$ & $-2.774\times10^{0}$\\
3 & 5 & $-5.057\times10^{-1}$ & $-5.054\times10^{-1}$\\
3 & 6 & $-2.996\times10^{-2}$ & $-2.993\times10^{-2}$\\
4 & 0 & $-9.717\times10^{-1}$ & $-9.714\times10^{-1}$\\
4 & 1 & $-4.565\times10^{0}$ & $-4.562\times10^{0}$\\
4 & 2 & $-7.880\times10^{0}$ & $-7.877\times10^{0}$\\
4 & 3 & $-6.021\times10^{0}$ & $-6.018\times10^{0}$\\
4 & 4 & $-1.869\times10^{0}$ & $-1.866\times10^{0}$\\
4 & 5 & $-1.330\times10^{-1}$ & $-1.327\times10^{-1}$\\
5 & 0 & $-1.044\times10^{0}$ & $-1.041\times10^{0}$\\
5 & 1 & $-3.844\times10^{0}$ & $-3.841\times10^{0}$\\
5 & 2 & $-4.995\times10^{0}$ & $-4.992\times10^{0}$\\
5 & 3 & $-2.626\times10^{0}$ & $-2.623\times10^{0}$\\
5 & 4 & $-4.306\times10^{-1}$ & $-4.303\times10^{-1}$\\
6 & 0 & $-3.592\times10^{-1}$ & $-3.589\times10^{-1}$\\
6 & 1 & $-1.093\times10^{0}$ & $-1.090\times10^{0}$\\
6 & 2 & $-1.108\times10^{0}$ & $-1.105\times10^{0}$\\
6 & 3 & $-3.741\times10^{-1}$ & $-3.738\times10^{-1}$\\
\end{longtable}

\section{Global identification from the three contact activities}
\label{sup:sec:activity-proof}
Use the same exact $\Delta,N_c,N_t,N_v,U,W$ as above and set
\begin{equation}
 U_E=y(\Delta+FN_t+GN_v),\qquad \rho=U/W,\quad\zeta=U_E/W.
\end{equation}
Then $K_E/s=U_E/(2\Delta)$.
Define
\begin{align}
 {\cal J}_{\rm a}={}&W(U_x(U_E)_y-U_y(U_E)_x)\nonumber\\
 &+U_E(U_yW_x-U_xW_y)
  +U((U_E)_xW_y-(U_E)_yW_x).
\end{align}
Exact polynomial arithmetic gives
\begin{align}
 &(U_xW-UW_x)((U_E)_yW-U_EW_y)\nonumber\\
 &\quad -(U_yW-UW_y)((U_E)_xW-U_EW_x)
   =W{\cal J}_{\rm a} .
\end{align}
Consequently $\det\partial(\rho,\zeta)/\partial(x,y)={\cal J}_{\rm a}/W^3$.
The 37 exact nonzero coefficients are strictly positive under a 90-decimal-digit interval evaluation of the true hyperbolic-tangent constants.
Table~\ref{sup:tab:activity-jacobian} gives outward decimal enclosures; Online Resource~2 retains each exact polynomial coefficient and binary endpoint.
Together with the already established $\rho_x>0$ and complete positive-$y$ level sets, this proves the global identification statement.

\begin{longtable}{rrl}
\caption{Coefficient enclosures of ${\cal J}_{\rm a}$.}\label{sup:tab:activity-jacobian}\\
\toprule $i$ & $j$ & $[x^iy^j]{\cal J}_{\rm a}$\\\midrule\endfirsthead
\toprule $i$ & $j$ & $[x^iy^j]{\cal J}_{\rm a}$\\\midrule\endhead
0 & 3 & $[6.20358\times10^{-1},\, 6.20359\times10^{-1}]$\\
0 & 4 & $[1.87070\times10^{0},\, 1.87071\times10^{0}]$\\
0 & 5 & $[1.88947\times10^{0},\, 1.88948\times10^{0}]$\\
0 & 6 & $[6.39127\times10^{-1},\, 6.39128\times10^{-1}]$\\
1 & 2 & $[1.44267\times10^{0},\, 1.44268\times10^{0}]$\\
1 & 3 & $[6.50337\times10^{0},\, 6.50338\times10^{0}]$\\
1 & 4 & $[1.04323\times10^{1},\, 1.04324\times10^{1}]$\\
1 & 5 & $[7.10967\times10^{0},\, 7.10968\times10^{0}]$\\
1 & 6 & $[1.73545\times10^{0},\, 1.73546\times10^{0}]$\\
2 & 1 & $[1.16553\times10^{0},\, 1.16554\times10^{0}]$\\
2 & 2 & $[8.28764\times10^{0},\, 8.28765\times10^{0}]$\\
2 & 3 & $[1.97137\times10^{1},\, 1.97138\times10^{1}]$\\
2 & 4 & $[2.07231\times10^{1},\, 2.07232\times10^{1}]$\\
2 & 5 & $[9.69926\times10^{0},\, 9.69927\times10^{0}]$\\
2 & 6 & $[1.57230\times10^{0},\, 1.57231\times10^{0}]$\\
3 & 0 & $[3.36919\times10^{-1},\, 3.36920\times10^{-1}]$\\
3 & 1 & $[4.66639\times10^{0},\, 4.66640\times10^{0}]$\\
3 & 2 & $[1.69838\times10^{1},\, 1.69839\times10^{1}]$\\
3 & 3 & $[2.60762\times10^{1},\, 2.60763\times10^{1}]$\\
3 & 4 & $[1.86207\times10^{1},\, 1.86208\times10^{1}]$\\
3 & 5 & $[5.67782\times10^{0},\, 5.67783\times10^{0}]$\\
3 & 6 & $[4.75271\times10^{-1},\, 4.75272\times10^{-1}]$\\
4 & 0 & $[9.97577\times10^{-1},\, 9.97578\times10^{-1}]$\\
4 & 1 & $[6.80692\times10^{0},\, 6.80693\times10^{0}]$\\
4 & 2 & $[1.58262\times10^{1},\, 1.58263\times10^{1}]$\\
4 & 3 & $[1.63405\times10^{1},\, 1.63406\times10^{1}]$\\
4 & 4 & $[7.52093\times10^{0},\, 7.52094\times10^{0}]$\\
4 & 5 & $[1.19684\times10^{0},\, 1.19685\times10^{0}]$\\
5 & 0 & $[9.85468\times10^{-1},\, 9.85469\times10^{-1}]$\\
5 & 1 & $[4.28806\times10^{0},\, 4.28807\times10^{0}]$\\
5 & 2 & $[6.67881\times10^{0},\, 6.67882\times10^{0}]$\\
5 & 3 & $[4.43058\times10^{0},\, 4.43059\times10^{0}]$\\
5 & 4 & $[1.05430\times10^{0},\, 1.05431\times10^{0}]$\\
6 & 0 & $[3.24810\times10^{-1},\, 3.24811\times10^{-1}]$\\
6 & 1 & $[9.81751\times10^{-1},\, 9.81752\times10^{-1}]$\\
6 & 2 & $[9.89661\times10^{-1},\, 9.89662\times10^{-1}]$\\
6 & 3 & $[3.32733\times10^{-1},\, 3.32734\times10^{-1}]$\\
\bottomrule\end{longtable}

\subsection{Relative response calculation}
For $\bm q=(K,K_M,J_M)$ or $(K_S,K_M,K_E)$, the main text uses
$\mathsf R_{ij}=(\gamma_j/q_i)\partial q_i/\partial\gamma_j$.
It is the Jacobian from logarithmic rates to logarithmic absolute readouts at nonzero readouts.
The reported $\kappa_2$ is $\sigma_{\max}/\sigma_{\min}$.
For A, $\|\mathsf R^{-1}\|_2$ is $1.97692960$ for the heat-and-activity readout and $1.06881482$ for three activities.
These inverse norms specify the linear amplification of Euclidean relative-coordinate perturbations.

To compute derivatives, use the column generator $Q$ and $Qp=0$, $\bm1^Tp=1$.
Differentiation with respect to $\log\gamma_j$ gives
\begin{equation}
 Q\,\partial_{\log\gamma_j}p=-Q_jp,\qquad
 \bm1^T\partial_{\log\gamma_j}p=0,
\end{equation}
where $Q_j$ contains contact $j$'s transitions and diagonal escape terms.
A normalization row makes this linear system nonsingular.
Differentiate the readout's stationary average, including its direct rate dependence.
The saved calculation uses 90 decimal digits, checks $Qp=0$ and the scale identity $\sum_j\mathsf R_{ij}=1$, and compares each derivative with a centered log-rate difference of step $10^{-20}$.
The largest difference across the four responses is below $1.8\times10^{-41}$.
The response matrices, singular values and inverse norms are supplied in Online Resource~2.

\section{Construction with matched heat means and total activity}
This section specifies the exact settings behind the rounded example.
First fix $s_0=1/10$ and put $e=u$.
Let
\begin{equation}
 F_0(g,u)=\big[J_S(s_0,g,u)-J_E(s_0,g,u)/500\big]\,
 \det M_{\rm full}(s_0,g,u),
\end{equation}
where $M_{\rm full}$ is the unnormalized moment matrix.
Exact elimination makes $F_0$ at most quadratic in $g$.
Writing $F_0=a(u)g^2+b(u)g+d(u)$, its positive branch is
\begin{equation}
 g(u)=\frac{-b(u)+\sqrt{b(u)^2-4a(u)d(u)}}{2a(u)}.
\end{equation}
The reference setting has $u_1=1/50$.
On the second root bracket below, $a>0$ and $d<0$, so the branch is positive and continuous.
Evaluating $F_0$ at $g=0,1,2$ reconstructs its coefficients exactly by the degree bound.

Define
\begin{equation}
 \Psi(u)=\frac{K(s_0,g(u),u)}{J_E(s_0,g(u),u)}
 -\frac{K(s_0,g(u_1),u_1)}{J_E(s_0,g(u_1),u_1)} .
\end{equation}
For $u_L=2.3982149091$, $u_R=2.3982149092$, the verified endpoint signs have outward enclosures
\begin{equation}
 \Psi(u_L)\in[-8.63,-8.62]\times10^{-10},\qquad
 \Psi(u_R)\in[1.238,1.239]\times10^{-9}.
\end{equation}
Throughout the bracket, the coefficient enclosures are
\begin{align*}
a&\in[0.000833,0.000834],\qquad b\in[-0.02593,-0.02592],\\
d&\in[-0.001547,-0.001546].
\end{align*}
The stationary probabilities and rates are positive and $J_E>0$.
Continuity supplies $u_2$ in the bracket with $\Psi(u_2)=0$.

Let $\gamma^{(A)}=(s_0,g(u_1),u_1)$ and
\begin{equation}
 \alpha=\frac{J_E(\gamma^{(A)})}{J_E(s_0,g(u_2),u_2)},\qquad
 \gamma^{(B)}=\alpha(s_0,g(u_2),u_2).
\end{equation}
Along both settings $J_S=J_E/500$ and $J_M=-(1+1/500)J_E$.
Common rate rescaling preserves the stationary distribution and multiplies currents, activities and $\ell_M$ by $\alpha$.
The equation for $\Psi$ then matches all heat means and $K$ exactly.
The reference has $\ell_M<0$; over the second bracket the scaled contribution is in
$[2.033,2.170]\times10^{-6}>0$.

\section{Finite-error enclosures and implementation}
The planning boxes are centered on the stored high-precision decimal benchmark means $(K,K_M,J_M)$ supplied in Online Resource~2.
The exact matched-root construction in Section~S4 and its stored finite-decimal representatives are distinguished here.
Relative half-width $\delta$ means
$I_q=[q-|q|\delta,q+|q|\delta]$, including the negative heat mean.
The ratio rectangle conservatively encloses dependencies from the shared denominator.

We fix a 50-digit decimal log-rate center $z_0$ and an explicit decimal preconditioner $C$.
An outward interval exponential of that exact decimal center evaluates every center exponential.
Polynomial derivatives are combined algebraically before interval evaluation and translated to the center by the full binomial expansion.
The matrix $I-CDf(z)$ is enclosed after algebraic combination, retaining cancellations from the fixed preconditioner.
The log-coordinate factors $x,y$ remain in the Jacobian.
The parameterized residual is $f(z_0)-Y$.
Both inverse-box inclusion and strict contraction are verified for the whole target rectangle.

Within a successful inverse box, mean-value enclosures of $c$, $j/s$ and $K/s$ give the information-contribution interval.
Calculations use arbitrary precision and directed interval rounding; the finite-error examples use 80 decimal digits.
The following diagnostics are extracted from the saved results.
\begin{table}[ht]\centering
\caption{Details of the four error boxes used in the article. Radii refer to $(\log x,\log y)$; displayed values are rounded diagnostics, with full precision in the saved certificate.}
\begin{tabular}{lrrrr}\toprule Setting & $\delta$ & First radius & Second radius & Contraction bound\\\midrule
A & $1\times10^{-3}$ & $3.93346\times10^{-3}$ & $5.97562\times10^{-3}$ & 0.00876127\\
B & $1\times10^{-5}$ & $6.22519\times10^{-3}$ & $6.24354\times10^{-3}$ & 0.109751\\
A & $3\times10^{-3}$ & $1.18240\times10^{-2}$ & $1.79506\times10^{-2}$ & 0.0281281\\
B & $3\times10^{-5}$ & $4.66899\times10^{-2}$ & $4.68275\times10^{-2}$ & 1.61740\\
\bottomrule\end{tabular}\end{table}

A contribution interval crossing zero does not certify a sign by this inverse-enclosure procedure.
Failure of inverse inclusion likewise gives no certificate from the tested trial box.
The direct activity-ratio test remains available; for setting B at $0.003\%$ mean half-width, it still certifies a positive contribution.
Box corners and individual parameter samples cannot replace the whole-box argument.
The budgets concern simultaneous intervals on corrected physical means.
Detector response, missed events and finite-record statistics enter through those input intervals.

\section{A sign-changing path at fixed total activity}
Use the exact settings of Section~S4 and set $(x_A,y_A)=(g_A/s_A,e_A/s_A)$, and similarly for $B$.
The wide-path certificate propagates the proved bracket $u_2\in[2.3982149091,2.3982149092]$ and the positive quadratic branch for $g(u_2)$ into these endpoint ratios.
The common scaling factor $\alpha$ cancels from the ratios at B.
Let $x(u)=(1-u)x_A+ux_B$, $y(u)=(1-u)y_A+uy_B$ with normalized $s=1$.
An interval check over $u\in[0,10^{-4}]$ gives
\begin{align}
 j(0)&\in[1.0049,1.0051]\times10^{-4},&
 j(10^{-4})&\in[-2.802,-2.800]\times10^{-4},\nonumber\\
 \dd j/\dd u&\in[-4.454,-3.229],&
 c&\in[-0.320,-0.282],\\
 K&\in[0.680,0.784],&
 K_M&\in[0.179,0.215],\qquad J_M\in[-0.044,-0.037].\nonumber
\end{align}
Thus $j$ has a unique simple zero on this interval while $c$ and the three means stay nonzero.
Denote this zero by $u_*$; the script and full endpoint-propagation output are supplied in Online Resource~2.

For fixed $K_*>0$, set $s(u)=K_*/K_{\rm sh}(x(u),y(u))$.
This common rescaling fixes total activity while preserving positive rates and the sign change.
The other means remain continuous and nonzero near $u_*$.
Any positive absolute or componentwise-relative observation tolerance therefore admits sufficiently close opposite-sign settings at this boundary.
This proves the absence of a uniform positive sign tolerance across the entire rate domain.

\section{Exact direction boundary and activity-only region}
\label{sup:sec:sign-appendix}
Keep the normalized polynomials $\Delta,N_c,N_t,N_v,U,W,V$ defined above.
Set
\begin{equation}
 P_j=-x(N_c+C\Delta+DN_t),\qquad
 (a_1,a_2,a_3,a_4)=
 \big(-[x^2y]P_j,-[x^2]P_j,[xy^2]P_j,[xy]P_j\big).
 \label{sup:eq:si-a}
\end{equation}
Exact polynomial cancellation gives $P_j=x(-a_1xy-a_2x+a_3y^2+a_4y)$.
This coefficient definition specifies the constants without rounding.
The four-term identity for $P_j$ holds with $A,B,C,D,F,G$ algebraically independent, and hence throughout the compensated pair-energy Fermi family at positive reservoir temperatures.
For $x>0$ and $\Delta\ne0$, the physical drift satisfies $j/s=P_j/\Delta$.
Where $a_1y+a_2\ne0$, the positive solutions of $j=0$ have
$x=y(a_3y+a_4)/(a_1y+a_2)>0$.
The nominal certificate $N_c<0$ identifies this drift-zero curve with the complete pair-information zero-contribution boundary used in the article.
The exact symbolic identity and coefficient formulas are supplied in Online Resource~2.

Let $D_0(y)=a_1y+a_2$, $x_0=y(a_3y+a_4)/D_0$, and define
\begin{equation}
 P(y)=\frac{D_0(y)^3}{y}U(x_0,y),\quad
 N(y)=\frac{D_0(y)^3}{y}W(x_0,y),\quad
 Q(y)=\frac{D_0(y)^3}{y}V(x_0,y).
 \label{sup:eq:si-PNQ}
\end{equation}
These expressions are polynomials, giving $R=P/N$ and $Z=Q/(2N)$.
The coefficient intervals in Table~\ref{sup:tab:direction-signs} establish
\begin{equation}
 N_c<0,\quad N>0,\quad P'N-PN'>0,\quad Q'N-QN'<0
 \qquad(x,y>0).
 \label{sup:eq:si-direction-signs}
\end{equation}
The main-text fixed-level-set argument then gives the complete direction classification.

For a degree-four polynomial $F(x,y)$, write
$F_4(\kappa,1)=\sum_{i+j=4}[x^iy^j]F\,\kappa^i$.
Since $x_0/y\to\kappa_*=a_3/a_1$,
\begin{equation}
 \rho_*=\frac{U_4(\kappa_*,1)}{W_4(\kappa_*,1)},\qquad
 h_*=\frac{V_4(\kappa_*,1)}{2W_4(\kappa_*,1)}.
 \label{sup:eq:si-limits}
\end{equation}
The limits at $y\downarrow0$ are $R,Z\to0$.
Outward-widened endpoint intervals are
\begin{align}
 \rho_*&\in[0.71558551898114014847528129092315,\,
             0.71558551898114014847528129092316],\nonumber\\
 h_*&\in[-0.13039380990316178685937837690663,\,
           -0.13039380990316178685937837690662].
 \label{sup:eq:si-limit-bounds}
\end{align}
For $0<\rho<\rho_*$, strict monotonicity of $R$ supplies a unique positive root of $R(y)=\rho$.
Verified endpoint bracketing, followed by monotonicity of $Z$, encloses $h_{\rm c}(\rho)$.
This supplies the direct mean-box test without enclosing all three rates.

For setting A, $h=-0.05476293242048\ldots$ and
$h_{\rm c}(\rho)=-0.05444370659490\ldots$.
A simultaneous relative half-width $0.1\%$ on the three means gives
$h_{\rm c}(\rho_+)-h_+>0.00010230$.
At $0.2\%$, this covering-rectangle margin is negative.
Each statement concerns that sufficient rectangle test; the exact shared-denominator feasible set is smaller.

\begin{table}[ht]
\centering
\caption{Nominal direction certificates. Each interval contains every nonzero coefficient of the indicated signed polynomial, or every listed constant. Decimal endpoints are rounded outward.}
\label{sup:tab:direction-signs}
\begin{tabular}{lcl}
\toprule
Signed polynomial or constants & Count & Common coefficient enclosure\\
\midrule
$-N_c$ & 7 & $[2.501795\times10^{-1},5.379938\times10^{-1}]$\\
$a_1,\ldots,a_4$ & 4 & $[1.230865\times10^{-2},1.012785\times10^{-1}]$\\
$N$ & 7 & $[8.084226\times10^{-5},4.151201\times10^{-3}]$\\
$P'N-PN'$ & 11 & $[1.909244\times10^{-9},5.065373\times10^{-6}]$\\
$-(Q'N-QN')$ & 11 & $[9.899858\times10^{-11},1.898819\times10^{-6}]$\\
\bottomrule
\end{tabular}
\end{table}
\begin{table}[ht]
\centering
\caption{Uniform coefficient enclosures over the six-parameter calibration box. Independent subbox hulls cover the entire box; the positive barrier implies the sufficient activity fraction 0.82.}
\label{sup:tab:calibration-signs}
\begin{tabular}{lcl}
\toprule
Signed polynomial or constants & Count & Common coefficient enclosure\\
\midrule
$\Delta$ & 7 & $[8.847726\times10^{-1},2.025326\times10^{0}]$\\
$-N_c$ & 7 & $[2.494864\times10^{-1},5.396504\times10^{-1}]$\\
$W$ & 12 & $[5.282785\times10^{-1},3.430218\times10^{0}]$\\
$a_1,\ldots,a_4$ & 4 & $[1.170197\times10^{-2},1.020026\times10^{-1}]$\\
$R_x$ & 24 & $[4.132111\times10^{-1},8.759465\times10^{0}]$\\
$N$ & 7 & $[7.529491\times10^{-5},4.307516\times10^{-3}]$\\
$0.82N-P$ & 7 & $[1.787126\times10^{-6},1.292559\times10^{-3}]$\\
\bottomrule
\end{tabular}
\end{table}

\section{A uniform positive-direction bound with uncertain calibration}
\label{sup:sec:calibration-appendix}
For $H_\vartheta=(J_{SM}\sigma_S\sigma_M+J_{SE}\sigma_S\sigma_E+
J_{ME}\sigma_M\sigma_E)/4$, use
\begin{align*}
 A&=a(J_{SM},J_{SE},T_S),& B&=b(J_{SM},J_{SE},T_S),\\
 C&=a(J_{SM},J_{ME},T_M),& D&=b(J_{SM},J_{ME},T_M),\\
 F&=a(J_{SE},J_{ME},T_E),& G&=b(J_{SE},J_{ME},T_E).
\end{align*}
The moment matrix, activities, $P_j$ and $N_c$ retain their polynomial definitions.
Keep compensated single-site energies, common zero chemical potential, contact assignments and positive state-independent attempts.
The calibration set is
\begin{equation}
 {\cal Q}=\{\vartheta:\ |\vartheta_i/\vartheta_{0,i}-1|\le10^{-3},\
 \vartheta_0=(2,1,3,6/5,1,7/2)\}.
 \label{sup:eq:si-calbox}
\end{equation}
For each polynomial coefficient $f(\vartheta)$, a mean-value interval extension gives
\begin{equation}
 f(\vartheta)\in f(\vartheta_0)+
 \sum_{i=1}^6[-r_i,r_i]\,\partial_i f({\cal Q}),\qquad
 r_i=10^{-3}\vartheta_{0,i}.
 \label{sup:eq:si-meanvalue}
\end{equation}
Polynomial definitions are expanded exactly before evaluation.
Automatic differentiation through the hyperbolic-tangent constants gives one implementation.
A second differentiates polynomial coefficients in $A,\ldots,G$ and applies the analytic Jacobian from physical parameters.
Dividing each charging-energy interval once while keeping the full temperature intervals gives eight subboxes covering the calibration set.
Their coefficient enclosures yield Table~\ref{sup:tab:calibration-signs}.

In particular, $\Delta,W,R_x,N$ have positive coefficients, all $a_i$ are positive, $N_c$ has negative coefficients, and every coefficient of $0.82N-P$ is positive throughout the set.
At any compatible parameter point, $\ell_M\le0$ implies $x\le x_0(y)$.
Since $\rho_x>0$,
\[
 \rho(x,y)\le\rho(x_0(y),y)=P(y)/N(y)<0.82 .
\]
This proves the uniform sufficient activity threshold.
The calculation uses activity polynomials and $P_j$; the heat polynomial for the nominal energy is used only at its specified calibration.

\section{From sampled charge-state trajectories to corrected mean intervals}
\label{sup:sec:measurement-appendix}
Assume a single physical jump flips one occupation bit.
Take $N_f$ equal frame intervals of length $\delta\tau$, and $T_{\rm obs}=N_f\delta\tau$.
The circuit is stationary, or transient contributions enter the supplied mean bounds.
Write $N_r$ for the true count of contact $r$ in one interval and
$d_r=n_r(\tau+\delta\tau)\mathbin{\oplus}n_r(\tau)$ for its true endpoint change.

\subsection{Missed events}
A calibrated bound $w_r(\sigma,\tau)\le\nu_r$ over the relevant states and recording period permits three independent Poisson proposal clocks.
Acceptance may depend on the whole current charge configuration.
The actual counts are dependent, while $N_r$ is bounded by its proposal count $P_r$.
The function $n-(n\bmod2)$ is nondecreasing, and
\begin{equation}
 0\le N_r-d_r\le N_r(N_r-1).
\end{equation}
Poisson parity gives
$\mathbb E[P_r-(P_r\bmod2)]
 =\nu_r\delta\tau-(1-e^{-2\nu_r\delta\tau})/2$.
The mean true and endpoint-change rates therefore obey
\begin{equation}
 0\le K_r-\kappa_r\le
 b_r=\nu_r-\frac{1-e^{-2\nu_r\delta\tau}}{2\delta\tau}
 \le\nu_r^2\delta\tau .
 \label{sup:eq:si-count-bias}
\end{equation}
This is a bound between means.
The rate cap comes from calibration, a hardware limit or an entire allowed parameter window.

\subsection{Label errors and the direction test}
Let each recorded bit at each frame have misclassification probability at most $\epsilon_r$.
A changed endpoint label alters the corresponding change indicator by at most one.
The two-endpoint union bound gives
\begin{equation}
 |\kappa_r^{Y}-\kappa_r|\le\beta_r=\frac{2\epsilon_r}{\delta\tau}.
 \label{sup:eq:si-label-bias}
\end{equation}
This mean bound allows errors correlated across frames, sites and source trajectories.

Let $[m_-,m_+]$ and $[o_-,o_+]$ jointly cover the labeled $M$ and combined $S,E$ endpoint-change means.
Set
\begin{equation}
 M_-=\max(0,m_--\beta_M),\quad
 O_+=o_++\beta_S+\beta_E+b_S+b_E.
 \label{sup:eq:si-bound-pair}
\end{equation}
On the coverage event, $M_-\le K_M$ and $K_O=K_S+K_E\le O_+$.
For a valid threshold $\theta\in(0,1)$,
$(1-\theta)M_--\theta O_+>0$ proves $K_M/(K_M+K_O)>\theta$.
Only non-$M$ missed counts enter the upper correction; missed $M$ events reduce the lower test.
The probability of a wrong returned positive decision is bounded by the input intervals' joint failure probability plus any calibration failure budget.
A finite-record statistical method supplies that coverage for the actual labeled time series, accounting for temporal dependence and the stated initialization or stationarity assumptions.
The label-error bound controls systematic mean bias; it does not itself construct a finite-record confidence interval.

\subsection{An endpoint heat estimator}
For consecutive true joint charge frames, take $\widehat q_M=H(\sigma_{\rm final})-H(\sigma_{\rm initial})$ when only the $M$ endpoint bit differs, and zero otherwise.
Let $Q_M$ sum all actual $M$ jump energy increments inside the interval, $N_O=N_S+N_E$, and
\[
 {\cal E}_M=\max_\sigma|H(\sigma^M)-H(\sigma)|=5/2
\]
at the nominal energy.
For uncertain charging energy, enclose these increments and $\mathcal E_M$ over its calibration range.

If $N_M=0$ or $N_O=0$, the estimator is exact.
Otherwise, when $\widehat q_M=0$,
$|Q_M-\widehat q_M|\le\mathcal E_M N_M\le\mathcal E_M N_MN_O$.
When $\widehat q_M\ne0$ and $N_O>0$, both non-$M$ endpoint bits have returned to their initial values, so $N_O\ge2$.
Then $|Q_M-\widehat q_M|\le\mathcal E_M(N_M+1)\le\mathcal E_M N_MN_O$.
Independent proposal clocks bound the product expectation, giving
\begin{equation}
 |J_M-\widehat J_M|\le\mathcal E_M\nu_M(\nu_S+\nu_E)\delta\tau .
 \label{sup:eq:si-heat-bias}
\end{equation}
The endpoint heat observable lies in $[-\mathcal E_M,\mathcal E_M]$.
The union bound on errors in six endpoint bits supplies the conservative label bias
\begin{equation}
 |\widehat J_M^Y-\widehat J_M|
 \le\frac{4\mathcal E_M(\epsilon_S+\epsilon_M+\epsilon_E)}{\delta\tau}.
 \label{sup:eq:si-heat-label}
\end{equation}
Response delay, integration and timing calibration determine the justified frame model and label probabilities.

\subsection{Sampling and planning budgets}
The simple count-bias bounds give a systematic budget for the observed positive-direction contrast:
\begin{align}
 \mathcal A\delta\tau+\frac{\mathcal B}{\delta\tau},\qquad
 \mathcal A&=\theta(\nu_S^2+\nu_E^2),\nonumber\\
 \mathcal B&=2[(1-\theta)\epsilon_M+\theta(\epsilon_S+\epsilon_E)].
 \label{sup:eq:si-observed-budget}
\end{align}
For positive $\mathcal A,\mathcal B$ and a fixed admissible error model, this bound is minimized at $\delta\tau=\sqrt{\mathcal B/\mathcal A}$, subject to the apparatus' allowed intervals.
The $\epsilon_r$ bounds are calibrated at the chosen sampling speed.

A planning condition based on the true contrast
$L_\theta=(1-\theta)K_M-\theta K_O$ also includes loss of $M$ counts.
For simultaneous intervals centered on measured labeled means, with half-widths $\eta_M,\eta_O$, put
$\eta=(1-\theta)\eta_M+\theta\eta_O$ and
$\mathcal A_{\rm pl}=(1-\theta)\nu_M^2+\theta(\nu_S^2+\nu_E^2)$.
On their coverage event,
\begin{equation}
 L_\theta>\mathcal A_{\rm pl}\delta\tau+
             \frac{2\mathcal B}{\delta\tau}+2\eta
 \label{sup:eq:si-plan}
\end{equation}
is sufficient for the conservative test to return positive.
The labeled mean may first shift adversely by its label bias, and the test deducts that bias again.
The statistical center may likewise lie one half-width adversely from its mean, while the interval endpoint deducts a further half-width.
These give the factors of two.
For advance planning, calibration and an appropriate time-series analysis provide attainable bounds on $\eta_M,\eta_O$ at the declared acquisition time.

\section{Evidence files and reproducibility}
Online Resource~2 contains exact coefficient definitions and binary interval endpoints for both identification schemes, matched-setting inputs and brackets, finite-error inverse boxes with their decimal centers and preconditioners, direct direction boundaries, all eight calibration subboxes, and the relative response matrices.
A SHA-256 manifest binds the supplied files.
The README gives commands for checking the saved evidence and recomputing each certificate separately.

The classification examples use fixed calibrated energy, temperatures, state-independent Fermi attempt rates and specified reservoir assignments.
They concern a contact contribution to pair mutual information.
A full joint charge trajectory already contains selected-contact activity; the result identifies sufficient retained summaries and supplies a model-consistency diagnostic.

\clearpage\endgroup

\end{document}